\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,booktabs,array}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}

\usepackage{tikz}

\hypersetup{pdfauthor={Yangcheng Li},pdftitle={Quantum Reconstruction from a Strict Prediction Advantage},pdfsubject={Local tomography, replay and quantum instruments},pdfdisplaydoctitle=true}
\title{\vspace{-1.6em}\bfseries Quantum Reconstruction from a\\[.15em] Strict Prediction Advantage}
\author{Yangcheng Li\\[.3em]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou, China\\[.15em]
\small\href{mailto:liyc@m.scnu.edu.cn}{\texttt{liyc@m.scnu.edu.cn}}}
\date{}
\newcommand{\E}{\mathbb E}

\newcommand{\Ad}{\operatorname{Ad}}

\newcommand{\gain}{\mathcal D}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\dd}{\,\mathrm d}
\begin{document}
\maketitle
\thispagestyle{plain}
\vspace{-1.1em}
\begin{abstract}
On two copies of a system, record a random sequence of waits and swaps. Can applying the same sequence twice help predict a product of detector signals? We prove that strict improvement over predicting zero, for every nonzero joint input difference, characterizes finite-dimensional complex quantum theory on the given systems, including exact implementation of all finite instruments. The criterion uses one local binary detector and independent local references on each of a cofinal family of pairs. It assumes a continuous clock and an exactly readable bit somewhere in the theory. Neither the local dimension nor a visibility condition enters the score. The proof bounds the trace of the mean replay operator strictly between zero and two. Its trace on each invariant subquotient is an integer, even before reversibility is known. We also give a finite version with a one-sided calibration and an alternative test using two orders and two resets. Real quantum theory separates improvement on product inputs and improvement on average from the required directional condition.
\end{abstract}

\section{What can a prediction advantage imply?}
A detector on the first of two systems can respond to a correlation after an interaction. It can even respond to a direction that no product measurement could have seen initially. Could a prediction built entirely from independent local references then be useful on \emph{every} input direction?

The task compares two products of signals. One uses a reference on a recorded sequence $H$ and a test input on another sequence $G$. The other interchanges their roles and inserts a repeated sequence on the test input. The cost is the mean squared difference between the products. The benchmark is the cost of always returning zero. The signals are contrasts of probabilities. Their products can be estimated on independent runs sharing classical records.

The reconstruction rests on two consequences of improvement. First, a reference that misses a direction in the detector's own metric gives zero cross term there. This forces the product preparations to span. Second, the prescribed coefficient of the predictor limits the number of invariant components of the dynamics. The latter step uses a signed count of fixed tensors for a random product. It works while the individual maps might still contract volume.

\paragraph{Relation to earlier results.}
The clock and swap of \cite[Theorems 1 and 10]{clock} give a signed replay test under visibility for all joint detectors, and a separate replacement criterion also using all detectors. We use the prediction rule of \cite[Eq.~(16)]{contact}. Its optimal worst-direction gain under an isotropic word moment was computed there \cite[Theorem 22]{contact}. We prove the converse implication from the strict sign of the gain before assuming a metric, visibility, a spanning reference law or a tensor product of state spaces. We use the volume and control theorem of \cite[Theorem 2]{clock} for the final passage to actual instruments.

An irreducible compact group action yields isotropic mean squares in probabilistic theories \cite[Lemma 13]{mdv}. The integral of the character on a square word is related to the Frobenius--Schur indicator \cite[Eq.~(25)]{kopp}. For the tensor trace method in the theory of indicators see also \cite[pp.~15--16]{ksz}. Here an integer is available from the two tensor symmetries of a bounded averaging operator before a group has been obtained. For finite word laws we give both a direct stationarity test and a weighted second-moment bound related to frame potentials \cite{gross}. The support estimates in Section~\ref{sec:finite} distinguish general orthogonal moments from the design bounds available after reconstruction \cite{scott,roy}.

Squared signals conditioned on a sequence also occur in protocols for estimating the coherence of noise \cite[Sec.~II]{wallman}. Girling, C\^irstoiu and Jennings \cite{girling} study unitarity in probabilistic theories and use resets in quantum benchmarking. Our criterion varies the joint input and compares the prediction to a zero baseline. It infers the action of the words on state differences without specifying a unitary design in advance.

\section{The experiment and the reconstruction theorem}\label{sec:experiment}
\subsection{Operational setting}
We use the finite-dimensional causal setting of \cite[Sec.~1.1]{clock}. The normalized states of a type $X$ form a compact convex base $\Omega_X$ of a proper cone spanning a real vector space $V_X$. The deterministic effect $u_X$ is unique, with $u_X\rho=1$ on the base. Every point of every base, including a composite base, is an available deterministic preparation. Events act linearly and positively on states. A finite instrument has subnormalized outputs with weights summing to one on normalized inputs. A channel is deterministic. Effects separate states, and outcomes may be grouped to give binary tests. We assume the existence, on some type, of a binary test taking values $0$ and $1$ on two states. This readable bit need not be the detector in the experiment.

Sequential and parallel composition, the trivial type, discarding, conditioning on outcomes, coarse-graining and finite classical randomization with arbitrary probabilities are allowed. Independent preparations and probabilities compose by products. Parallel composition is bilinear, $u_{XY}=u_X\otimes u_Y$, and the interchange law holds also on correlated inputs. Permutation and regrouping are natural reversible identifications. Events are identified by all their experiments, including extensions by untouched systems. We impose no closure assumption on achievable instruments.

Write $W_X=\ker u_X$. Any vector in $W_X$ is a scaled state difference since $\Omega_X-\Omega_X$ contains a neighborhood of zero in $W_X$. The span of product preparations on $XY$ has dimension $\dim V_X\dim V_Y$ by pairing product bases with separating local effects. Its equality with $V_{XY}$ is equivalent to local tomography on this cut. Indeed the local effects span their dual spaces, and the product tests have exactly the indicated rank.

By \emph{full quantum theory} we mean compatible complex matrix state spaces with the usual tensor products on the given types. Actual instruments with any finite label set are exactly the jointly implemented families of completely positive maps whose sum preserves trace. This requires the given probabilities and finite procedures. The collection of types need not contain every Hilbert dimension.
\subsection{Records and references}
A family of nontrivial types is \emph{cofinal} if every type is a tensor factor of one of its members. On each tested $X$ use
\[
 B=XX,\qquad W=W_B,\qquad r=\dim V_X,\qquad m=\dim W,\qquad m+1\ge r^2 .
\]
The dimensions occur in the analysis only. The two instructions on $B$ are the interchange $\Sigma$ and the unit wait $T=T_1$ of an actual continuous semigroup $T_t$ for $t\ge0$, with $T_0=I$. Continuity on isolated states suffices here. All memory passed between uses is included in the register. A wait may couple the two systems. It is linearly invertible because $T_t=(T_{t/k})^k$ and $T_{t/k}$ is close to $I$ for large $k$. Its inverse need not be available.

Choose the instructions independently with equal probabilities, writing $G_j=D_j\cdots D_1$, $G_0=I$. For a word observable $L$ use
\begin{equation}\label{eq:mean}
 \av{L(G)}=\lim_{n\to\infty}\frac1n\sum_{j=0}^{n-1}\E L(G_j).
\end{equation}
For a cutoff $n$, each record has a uniform length in $\{0,\ldots,n-1\}$. Different symbols $G,H,F$ denote independent records, including their lengths. Take the limit of these averages. Reuse of a record means the same ordered instructions. All relevant moments exist by Lemma~\ref{lem:integer} below.

Choose one nonconstant physical binary outcome $b_X$ and use $b=b_X\otimes u_X$ throughout. Draw the two local samples independently from the same finite law of local states or half differences of states, independently also of \emph{all} word records. Use the same reference in both products of \eqref{eq:predict}. For the two samples $\xi,\xi'$ and a fixed local blank $\omega$, form
\begin{equation}\label{eq:ref}
 Y=\xi\otimes\xi'-u_X(\xi)u_X(\xi')\,\omega\otimes\omega\in W.
\end{equation}
There is no spanning requirement. For two half differences the reference signal is a signed combination of four product runs with coefficients $\pm1/4$. All signed combinations and rescalings are performed on data.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=.77cm,>=stealth,thick,
 op/.style={draw,rounded corners=2pt,minimum width=.76cm,minimum height=.5cm,fill=blue!4},
 readbox/.style={draw,rounded corners=2pt,minimum width=.6cm,minimum height=.48cm,fill=teal!8}]
\foreach \x/\tit in {0/Target,7/Prediction}{
 \node[anchor=west,font=\small\bfseries] at (\x+.05,2) {\tit};
 \foreach \y/\z in {1/Y,0/v}{
 \node at (\x+.36,\y) {$\z$};
 \draw[->] (\x+.72,\y)--(\x+4.65,\y);
 \node[readbox] at (\x+5,\y) {$b$};}
 \draw (\x+5.48,1)--(\x+5.83,1)--(\x+5.83,0)--(\x+5.48,0);
 \node[draw,circle,fill=white,inner sep=1.4pt] at (\x+5.83,.5) {$\times$};}
\node[op] at (3.71,1) {$H$};\node[op] at (3.71,0) {$G$};
\node[op] at (10.71,1) {$G$};\node[op] at (10.71,0) {$H$};
\node[op,fill=orange!10] at (8.45,0) {$F$};\node[op,fill=orange!10] at (9.45,0) {$F$};
\draw[thin] (8.08,-.5)--(8.08,-.69)--(9.82,-.69)--(9.82,-.5);
\node[font=\footnotesize] at (8.95,-1.05) {same record};
\end{tikzpicture}
\caption{The two rows are separate contrast estimates. The bottom right runs $F$ twice in succession and then $H$. Average over $F$ with $H$ fixed before computing the squared prediction error.}\label{fig:task}
\end{figure}

\subsection{A fixed prediction rule}
For $0\ne v\in W$, Figure~\ref{fig:task} specifies the target $A$ and predictor $\widehat A$. We measure the reduction $\gain(v)$ in mean squared error.
\begin{align}
 A&=(bHY)(bGv),&
 \widehat A&=(bGY)\av{bHF^2v}_F,\label{eq:predict}\\
 \gain(v)&=\E A^2-\E(A-\widehat A)^2 .\label{eq:gain}
\end{align}
The outer expectation includes the local draws and the independent $G,H$ averages. There is no intermediate readout in $F^2$. Two independent inner records estimate the square of the inner mean. Independent repetitions at the same settings estimate products of probabilities. The task concerns a fixed relation among conditional means, with no fitted coefficient. It does not demand a prediction of individual binary trial outcomes.

\begin{theorem}[Reconstruction from a strict prediction advantage]\label{th:main}
Full quantum theory is equivalent to the existence on a cofinal family of squares of the clocks, detectors, blanks and laws above such that
\begin{equation}\label{eq:positive}
 \boxed{\quad \E(A-\widehat A)^2 < \E A^2\quad\text{for every }0\ne v\in W .\quad}
\end{equation}
On each passing square the product span is full, the sampled instructions preserve volume and their real commutant on $W$ consists only of scalars. For every binary outcome $a$ on that square,
\begin{equation}\label{eq:law}
   \av{aG^2v}=\frac{av}{m},\qquad m=r^2-1 .
\end{equation}
The converse can use any nonconstant local binary detector.
\end{theorem}

The same choices must work for all $v$ on a given square. No uniform lower bound over the family is stipulated. The universal quantifier includes differences of correlated preparations, even though the reference itself uses only independent local inputs.
\section{Why the sign determines the structure}\label{sec:proof}
\subsection{An integer before reversibility}
Allow any finite alphabet of linearly invertible channels on a register with nonzero difference space $W$, sampled independently with fixed positive probabilities $p_i$. Write $D_i$ also for their restrictions to $W$. All products are uniformly bounded because they preserve the difference body in the sense of inclusion. Uniform boundedness passes to invariant subspaces and quotients.

\begin{lemma}[Integral trace of replay]\label{lem:integer}
The averages of word entries and their pairwise products exist. On any common invariant subquotient $U$ the induced operator $Z_U=\av{G_U^2}$ satisfies
\begin{equation}\label{eq:integer}
 \Tr Z_U=\dim\ker(I-P_U)_{\rm sym}-\dim\ker(I-P_U)_{\rm alt},
 \qquad P_U=\sum_i p_i D_{i,U}\otimes D_{i,U}.
\end{equation}
The two kernels are taken on symmetric and alternating tensors, respectively.
\end{lemma}
\begin{proof}
The first and second moment operators have powers equal to the expected word and expected tensor square at each length. These powers are bounded, also on any subquotient. Finite-dimensional Cesàro averaging projects onto the fixed space, as is seen on Jordan blocks. Write $\Pi_U$ for the second-moment projection. The flip $\tau(x\otimes y)=y\otimes x$ commutes with $P_U$ and $\Pi_U$. Contracting indices gives
\[
 \Tr Z_U=\av{\Tr(G_U^2)}
 =\av{\Tr(\tau(G_U\otimes G_U))}=\Tr(\tau\Pi_U).
\]
On the two eigenspaces of $\tau$ the last trace counts the ranks with opposite signs. No orthogonality is needed. To illustrate this point, take the two equally likely maps
\[
 D_0=\begin{pmatrix}1&0\\0&1/2\end{pmatrix},\qquad
 D_1=\begin{pmatrix}1&1/2\\0&1/2\end{pmatrix}
\]
on the differences of the last two vertices of a classical triangle from the first. Both keep the first two vertices fixed and transfer half the mass of the third to one of the fixed vertices. In tensor order $11,12,21,22$ the mean tensor operator is triangular with diagonal $1,1/2,1/2,1/4$. Its limiting projection has first row $(1,1/2,1/2,1/3)$ and other rows zero. It is oblique. Replay has first row $(1,1/2)$ and second row zero. Its trace is one, but its quotient trace vanishes. This is why the strict positivity argument below is essential.
\end{proof}

\subsection{The gain as a contraction}
In real coordinates restrict rows and maps to $W$ and set
\begin{equation}\label{eq:moments}
 M=\av{G^{\mathsf T} b^{\mathsf T} bG},\qquad
 S=\E YY^{\mathsf T},\qquad Z=\av{G^2},\qquad \kappa=\Tr(SM).
\end{equation}
Here $S$ is an uncentred second moment. The same algebra holds for an arbitrary independent, finitely supported reference $Y$ in $W$ and any finite word law. Independence in \eqref{eq:predict} gives
\begin{align}
 \E A^2&=\kappa\,v^{\mathsf T}Mv,\nonumber\\
 \gain(v)&=2(Zv)^{\mathsf T}MSMv-\kappa(Zv)^{\mathsf T}MZv .\label{eq:gainform}
\end{align}
For instance, with $Y$ fixed the two cross-term averages are $Y^{\mathsf T}MZv$ and $Y^{\mathsf T}Mv$. The inner replay has already been averaged to obtain $Z$.

Strict improvement implies $\kappa>0$ and $M>0$ since $\E A^2$ must be positive on every nonzero $v$. Also $S>0$, since a nonzero $v$ with $SMv=0$ would give nonpositive gain. In particular the actual reference values span $W$. All values in \eqref{eq:ref} belong to the product span, and adjoining $\omega\otimes\omega$ adds the normalization direction. This proves tomography on the tested square without any hypothesis about the motion.

Use a change of coordinates making $M=I$, transforming $S$ by congruence and $Z$ by similarity. Write $N=S/\Tr S$ in the new coordinates. The gain satisfies
\begin{equation}\label{eq:square}
 \frac{\gain(v)}{\kappa}
  =2(Zv)^{\mathsf T}Nv-\|Zv\|^2
  =\|Nv\|^2-\|(Z-N)v\|^2 .
\end{equation}

\begin{lemma}[One irreducible component]\label{lem:trace}
Under the word averaging \eqref{eq:mean}, strict gain on every nonzero $v$ implies real irreducibility of the letters and $\Tr Z=1$.
\end{lemma}
\begin{proof}
Equation~\eqref{eq:square} and compactness of the unit sphere give
\[
 R=(Z-N)N^{-1},\qquad \|R\|_{\rm op}<1,\qquad Z=(I+R)N .
\]
Consequently $|\Tr Z-1|=|\Tr(RN)|\le\|R\|_{\rm op}<1$, using $N>0$ and $\Tr N=1$. Moreover $Z$ is similar to $N^{1/2}(I+R)N^{1/2}$, whose symmetric part is positive definite. All eigenvalues have strictly positive real part. The integer in \eqref{eq:integer} for $U=W$ must therefore be one.

If a nonzero proper subspace were invariant under the letters, each word and $Z$ would be block upper triangular in an adapted basis. Both diagonal blocks of $Z$ would have positive trace since their eigenvalues are among those of $Z$. Each trace is an integer by Lemma~\ref{lem:integer}, applied to the subspace and the quotient. Their sum cannot be one.
\end{proof}
\subsection{From irreducibility to the replay law}
\begin{lemma}[Isometries and a scalar commutant]\label{lem:orth}
Under the hypotheses of Lemma~\ref{lem:trace}, all letters are orthogonal in the detector metric. The word second moment and its replay contraction in these coordinates are
\begin{equation}\label{eq:haar}
 \Pi_0=\frac{\operatorname{vec}(I)\operatorname{vec}(I)^{\mathsf T}}{m},
 \qquad Z=I/m .
\end{equation}
\end{lemma}
\begin{proof}
Appending an independent instruction at the input shifts the length average by one. Hence $M=\sum_i p_iD_i^{\mathsf T}MD_i$. In $M=I$ coordinates maximize $\|v\|^2$ on the difference body. We give the volume argument of \cite[Lemma 3]{clock} for this metric. Each image of a maximizer is a maximizer by the stationary identity. The maximizers span by irreducibility. For a letter $D$ and maximizer $v$, the expression $\|D^jv\|^2-\|v\|^2$ vanishes for $j\ge0$. It is a coefficient of the powers of the invertible matrix $(D\otimes D)\oplus 1$, so its linear recurrence extends the vanishing to negative $j$. Both positive and negative powers are bounded on a spanning set. Hence $|\det D|=1$. Every $\Tr(D_i^{\mathsf T}D_i)$ is at least $m$ by the arithmetic-geometric mean inequality, with equality only for an orthogonal matrix. Their weighted average is $m$. Thus each letter is orthogonal. This is also consistent with the constant spectral radius theorem of Protasov and Voynov \cite[Theorem 2]{pv}. Every word has spectral radius one since all its positive powers preserve a maximizer's length and remain uniformly bounded.

The closure of the words is a compact group $\mathcal G$. Indeed powers of an orthogonal matrix return arbitrarily close to $I$, so its inverse lies in the closure. Equality in the convex norm bound shows that a fixed tensor of $\sum_i p_i D_i\otimes D_i$ is fixed by every letter. The orthogonal complement of the common fixed space is also invariant, so the Cesàro projection agrees with Haar averaging on $\mathcal G$. The same holds for first moments.

Identify tensors with matrices by $x\otimes y\leftrightarrow xy^{\mathsf T}$. Fixed tensors are exactly the commutant. Its symmetric part is the scalar line by the spectral theorem and irreducibility. Formula~\eqref{eq:integer} and $\Tr Z=1$ exclude any alternating fixed tensor. The remaining orthogonal projection is $\Pi_0$, giving
$\av{G_{ij}G_{kl}}=\delta_{ik}\delta_{jl}/m$. Summing $\av{G_{ij}G_{jl}}$ over $j$ gives the replay formula.
\end{proof}

\subsection{Completion and quantum realization}\label{sec:complete}
\begin{proof}[Proof of Theorem~\ref{th:main}]
We have proved the assertions on each passing square. For any two types $A,C$, choose a tested $X$ containing $AC$ as a factor. Pad $A$ in one copy and $C$ in the other with fixed blanks. The resulting channel on joint inputs has a left inverse given by discarding the blanks. Since products span the square, applying this left inverse shows that products span $AC$. Thus local tomography holds on all cuts.

We now invoke the precise sufficient condition of \cite[Theorem 2]{clock}. In the operational setting of Section~\ref{sec:experiment}, local tomography and a finite irreducible list of volume-preserving channels on each of a cofinal family of registers imply full quantum theory if the volume-preserving channels on some register contain a nonsingleton compact connected set. Volume refers to absolute determinant on the difference space. Here the registers are $XX$ with the lists $T,\Sigma$. Any channel has absolute determinant at most one by inclusion of the normalized base in itself under the channel. Since $T=T_{1-t}T_t$ for $0\le t\le1$, the entire arc preserves volume. The arc is nonconstant since $\Sigma$ alone is reducible on $W$ of dimension $m\ge3$. These verify all the hypotheses, including the physical availability of the arc. Equivalently, every nonzero difference has a spanning word orbit and \eqref{eq:law} gives $1/(r^2-1)>1/r^2$, the test in \cite[Theorem 1]{clock}.

Conversely, let the local Hilbert dimension be $d\ge2$. By \cite[Lemma 9]{clock} one can choose a periodic unitary clock whose unit sample and swap have scalar commutant on traceless Hermitian matrices. Its period can be $2d^6+1$. In Hilbert--Schmidt coordinates the word moment is $\Pi_0$ and $M$ is a positive scalar matrix for any nonconstant detector.

Use the isotropic preparation of \cite[Secs.~5.3 and 8.2]{contact}. Let $\omega=I/d$ and let $F_i$ be a real orthonormal basis of traceless Hermitian matrices. Choose $\epsilon>0$ so that every $\omega\pm\epsilon F_i$ is a state. Sample $\omega$ with probability $p$ and otherwise a uniform half difference $\epsilon F_i$, choosing
\begin{equation}\label{eq:local}
 \frac{p}{d}=\frac{(1-p)\epsilon^2}{d^2-1}.
\end{equation}
The local second moment is scalar on the entire Hermitian space. Independence gives a scalar second moment on the tensor square, and the blank subtraction is orthogonal projection off the identity direction. Thus $N=I/m$ in the coordinates of \eqref{eq:square}. With $Z=I/m$ this gives $\gain(v)/\E A^2=1/m^2$ for every nonzero $v$.
\end{proof}

\paragraph{Size of the advantage.}
The gain formula of \cite[Theorem 22]{contact} now follows for the recovered experiment. In detector coordinates,
\begin{equation}\label{eq:rate}
 \Gamma(v)=\frac{\gain(v)}{\E A^2}
 =\frac{2}{m}\frac{v^{\mathsf T}Nv}{\|v\|^2}-\frac1{m^2}.
\end{equation}
The sign condition requires $\lambda_{\min}(N)>1/(2m)$. Since the eigenvalues sum to one, the least gain is at most $1/m^2$, attained precisely for $N=I/m$. Thus the qualitative condition is compatible with an optimum tending rapidly to zero.

\begin{corollary}[One device at unbounded widths]\label{cor:width}
Suppose every type is a factor of a finite power of one nontrivial wire $A_0$. Use one clock on two wires whose adjacent placements are continuous semigroups on every power. At width $n\ge2$ choose uniformly among the $2(n-1)$ adjacent waits and swaps at each step. Use one fixed first-wire detector, one blank and one local law at all widths, with all local draws independent of the records. Set
\[
 Y_n=\xi_1\otimes\cdots\otimes\xi_n
   -\left(\prod_{i=1}^n u_{A_0}(\xi_i)\right)\omega^{\otimes n}
\]
for independent draws. Full quantum theory is equivalent to the existence of such choices with strict gain in every joint direction at an unbounded set of widths.
\end{corollary}
\begin{proof}
The argument through Lemma~\ref{lem:orth} applies at each tested width. Full rank of the reference moment implies spanning by fully factorized preparations. Padding two arbitrary types in disjoint blocks of a sufficiently large tested power and discarding the blanks gives tomography. Swaps alone fix the nonzero difference of two distinct identical-factor powers and are reducible. Some placed wait therefore gives a nonconstant volume-preserving arc. The control theorem applies as above.

Conversely the two-wire clock constructed in the proof of \cite[Theorem 11]{clock} generates with swaps the full projective unitary group in closure at each width. Hence its adjoint commutant is scalar. Equation~\eqref{eq:local} gives a scalar moment on each tensor power before removing the blank direction. This yields the optimal positive gain at every width with the same local readout.
\end{proof}
\section{Finite prediction with a one-sided calibration}\label{sec:finite}
A finite law on actual words need not reproduce the length average. We give a test using just one end of the chosen words. Let $\nu$ have finite support $\mathcal L$ and let $v,w$ range over a calibrated basis of joint differences. For $a,c\in\mathcal L$ define the observable bilinear forms
\[
 B_{ac}(v,w)=\E_{g\sim\nu}(bagv)(bcgw).
\]
The two runs use the same $g$ and can have different readout sequences $a,c$. At the input end check
\begin{equation}\label{eq:right}
 B_{ac}(Dv,Dw)=B_{ac}(v,w)
 \qquad(D=T,\Sigma,\quad a,c\in\mathcal L).
\end{equation}
In the prediction experiment replace the three independent length averages by independent draws from $\nu$, still repeating the chosen $F$.

\begin{theorem}[Finite prediction]\label{th:right}
Under the same physical assumptions as Theorem~\ref{th:main}, full quantum theory is equivalent to the existence on the cofinal squares of a finite law satisfying \eqref{eq:right} and strict prediction gain on all nonzero directions. The finite second moment then equals the length-averaged second moment. For the existence assertion one can choose a clock admitting a uniform list with repetitions.
\end{theorem}
\begin{proof}
The finite version of \eqref{eq:gainform} forces $M_\nu>0$. Thus $\{ba:a\in\mathcal L\}$ spans $W^*$. Since the inputs span as well, \eqref{eq:right} is the matrix equality
\[
 P_\nu(D\otimes D)=P_\nu,\qquad P_\nu=\E_{g\sim\nu}g\otimes g .
\]
Applying $b\otimes b$ on the left shows $D^{\mathsf T}M_\nu D=M_\nu$. Hence the letters are orthogonal in this metric. By the compact group argument of Lemma~\ref{lem:orth}, the length-averaged moment $\Pi_{\mathcal G}$ projects onto the common fixed tensors. Right invariance gives $P_\nu=P_\nu\Pi_{\mathcal G}$. Every word fixes that range pointwise, so $P_\nu=\Pi_{\mathcal G}$. All terms in \eqref{eq:gainform} are contractions of this moment or products of such contractions with the same reference law. Theorem~\ref{th:main} now applies. Conversely the finite averaging construction below applied to the quantum clock in Section~\ref{sec:complete} gives both tests.
\end{proof}

\begin{proposition}[Support on actual words]\label{prop:cost}
On a square with strict gain in Theorem~\ref{th:main}, let $\ell_*$ be the minimum support size of a finite law reproducing the length-averaged second moment. Count distinct actions, with one representative word per action. On the isolated register,
\begin{equation}\label{eq:cost}
 m^2\le\ell_*\le 1+
 \left(\frac{m(m+1)}2-1\right)^2+
 \left(\frac{m(m-1)}2\right)^2 .
\end{equation}
Under the full cofinal hypothesis, let $h=d^2$ be the Hilbert dimension of the square after reconstruction, so $m=h^2-1$. The stronger bounds are
\begin{equation}\label{eq:design}
 m^2+1\le\ell_*\le
 \frac{h^8-6h^6+25h^4-28h^2+16}{4}.
\end{equation}
Equality on the left of \eqref{eq:design} requires uniform weights and $\Tr(g_i^{\mathsf T}g_j)=-1/m$ for distinct actions in orthonormal coordinates. Conversely $m^2+1$ word actions with these pairwise products suffice.
\end{proposition}
\begin{proof}
\emph{Isolated square.}
Reshuffling \eqref{eq:haar} gives
$\E_\nu\operatorname{vec}(g)\operatorname{vec}(g)^{\mathsf T}=I_{m^2}/m$.
Rank gives the first lower bound. For the upper bound use the averaging argument of \cite[Sec.~8.1]{contact}, related to finite cubature \cite{bayer}. The Haar mean lies in the relative interior of the convex hull of $g\otimes g$ over the compact word closure. A supporting affine functional nonnegative there with zero average must vanish everywhere by full support. Surround the mean by a small relative simplex in this hull. Express its vertices as finite convex combinations and approximate the terms by actual words. The new vertices stay in the affine hull and the simplex still contains the mean if the approximations are sufficiently close. In affine dimension zero a single word suffices. Each $g\otimes g$ is block diagonal on the metric line, traceless symmetric tensors and alternating tensors, with fixed first block. Carathéodory's theorem gives \eqref{eq:cost} from the sum of squares of the other two block sizes.

\emph{After reconstruction.}
Each letter is now a completely positive trace-preserving map carrying the matrix base onto itself. Indeed its compact image has full volume, whereas a proper closed convex subset of the base misses a relatively open portion of positive volume. It permutes pure states and preserves the centroid, so it is unital. In a dilation $C(A)=V^*(A\otimes I)V$ with $V$ isometric, the projection identity for each rank-one projection $P$ gives $(I-VV^*)(P\otimes I)V=0$ by taking a squared norm. These projections span, so $C$ is a matrix automorphism, hence a unitary conjugation. The detector metric is proportional to the Hilbert--Schmidt metric by the scalar commutant.

In these coordinates the map $B_0(A\otimes C)=i[A,C]$ from $W\otimes W$ to $W$ is onto. Indeed its image is an ideal in the simple real Lie algebra of traceless Hermitians with this bracket, and is nonzero. It intertwines $g\otimes g$ with $g$ and kills the metric tensor. Hence any sampler with $P_\nu=\Pi_0$ satisfies
\[
 (\E_\nu g)B_0=B_0P_\nu=B_0\Pi_0=0,\qquad \E_\nu g=0 .
\]
The full conjugation action is $1\oplus g$. Its tensor-square average therefore agrees with Haar on the full unitary group, whose traceless adjoint action has scalar real commutant by simplicity of the complexification. Complexifying and permuting tensor factors identifies this condition with the weighted unitary $2$-design condition. Conversely a weighted $2$-design supported on word unitaries gives the required moment by restriction.

Thus the lower bound and equality constraint in \eqref{eq:design} are the design bound of Scott \cite[Theorem 5.5]{scott}, also covered by \cite[Corollary 20]{roy}. Directly, the vectors
$z_g=(1,\sqrt m\,\operatorname{vec}(g))$ have identity second moment and squared length $1+m^2$. With exactly $1+m^2$ points the columns $\sqrt{\nu(g)}z_g$ must be orthonormal. This gives the weights and pairwise products, and the argument reverses.

For the upper bound we use the dimension calculation of Roy and Scott \cite[Theorem 7, the dimension table and Theorem 21]{roy}. On $U(h)$ the complex span of monomials of bidegree $(2,2)$ in the entries of $U$ and $\overline U$ has dimension $D(h,2,2)$ given by the right side of \eqref{eq:design} for $h\ge3$. Here $h\ge4$. This space contains the constant function and all entries of $g\otimes g$. The latter are real-valued, so real linear independence implies complex linear independence. The affine dimension on the word closure is at most $D(h,2,2)-1$. Applying the same simplex and support reduction argument \emph{on this closure} gives the bound using only actual words, even when the closure is a proper subgroup.
\end{proof}

\paragraph{A further restriction for integral traces.}
Under the cofinal hypothesis, if every relative action has integral trace, put $t_g=\Tr(f^{\mathsf T}g)$ for a fixed support point $f$. The two moments give $\E_\nu t_g=0$ and $\E_\nu t_g^2=1$. As $t_g(t_g+1)\ge0$ on integers, the term at $f$ alone yields
\begin{equation}\label{eq:integral}
 1\ge\nu(f)m(m+1),\qquad \ell_*\ge m(m+1)
\end{equation}
when the integrality condition holds throughout the word set. This is the numerical Clifford bound of \cite[Conjecture 4]{gross} under an extra arithmetic hypothesis, which holds for signed permutations. The argument makes no such assertion for unrestricted unitary designs.

\paragraph{Uniform sampling and one clock.}
For a uniform list we are free to choose the clock. Absolute irreducibility of the adjoint action with swap is open by the rank of the linear commutator equations. Near the sampled unitary of \cite[Lemma 9]{clock} choose $U$ with entries in $\mathbb Q(i)$. Such unitaries are dense by the Cayley transform of rational skew-Hermitian matrices after avoiding the exceptional eigenvalue. A Hermitian logarithm in the convention $U=\exp(iH)$ supplies the continuous clock. Use the basis of diagonal differences and real and imaginary off-diagonal Hermitian units. The adjoints and Gram matrix are rational. In these coordinates the invariant second-moment projection is rational too, since it uses the metric and its inverse. On the positive support found above the moment equations and normalization have rational coefficients. Rational solutions are dense in this affine solution space by elimination. Choose one with all weights positive and clear denominators.

One can make this choice simultaneously for Corollary~\ref{cor:width}. In the same open set choose $|\Tr U|^2$ nonintegral, avoiding finitely many level sets of a nonconstant real analytic function. It is rational. Finite projective order would make it a sum of roots of unity and hence an algebraic integer, a contradiction. The closure of the projective group generated by $U$ and swap is an infinite compact Lie group. We spell out the density argument of \cite[Lemma 3.4]{sawicki} in this case. Its nonzero Lie algebra is invariant under the two adjoints, hence equals the full traceless skew-Hermitian algebra by irreducibility. At larger widths swaps route the two-wire actions to any pair. Inductively the Lie algebra contains the local traceless algebras on the first $n-1$ wires and on the last, together with a nonzero traceless simple interaction across the cut. Conjugating the interaction independently on both sides spans the product of the two traceless spaces by simplicity, completing the Lie algebra as in \cite[Sec.~6]{clock}. Rationality holds at each width, so the same device admits a uniform list at each width, with lists allowed to vary.

\paragraph{A qualification on uniformity.}
The existence of a uniform list depends on the clock. For a fixed dimension and a fixed finite list of words with specified repetitions, the condition $P_\nu=\Pi_0$ in Hilbert--Schmidt coordinates is real analytic in the sampled unitary. At the identity sample it fails, since swap and identity have a nonscalar commutant. The solution set therefore has Haar measure zero in the connected unitary group by the analytic zero-set theorem in local charts \cite{zero}. The countable union over lists still has measure zero. Thus a generic sample in the open set of passing quantum clocks admits finite positive weights but no exact uniform list.

\paragraph{Settings and trials.}
With a known basis of $m$ differences, $m(m+1)/2$ values of the gain on basis vectors and pair sums recover its symmetric matrix by polarization. A pair sum is a scaled difference of mixtures. Strict gain means positive definiteness of this matrix, a stronger test than checking signs on the basis. The support bound controls neither the lengths of words nor the repetitions after clearing denominators. The assumptions of calibrated spanning and exact probabilities are substantive. Section~\ref{sec:limits} shows why a finite law without calibration would change the result.
\section{Two orders and two resets}\label{sec:orders}
The product reference tests composition and dynamics together. We now measure those two properties separately. Keep the clock, local detector and averaging rule \eqref{eq:mean}. Neither independent reference lists nor a repeated block are required for this alternative.

\subsection{Calibrating one contrast}
Measure the quadratic form and require
\begin{equation}\label{eq:balance}
 Q(v)=\langle(bGv)^2\rangle,\qquad
 Q(v)>0\ \ (v\ne0),\qquad Q(\Sigma v)=Q(v).
\end{equation}
This asks that the detector retain some contrast in each direction and that interchanging the initial labels leave this mean square unchanged. It makes no demand on the outputs of any other detector.

Choose a direction $x$ with unit direct contrast and the least mean square. Thus
\begin{equation}\label{eq:match}
 bx=1,\qquad q=Q(x)=\min_{bv=1}Q(v),\qquad f(g)=bgx .
\end{equation}
This is a calibration. It exists uniquely by \eqref{eq:balance}. Equivalently, minimize $Q(v)/(bv)^2$ over ordinary input differences with nonzero direct contrast, then divide by that contrast. Once calibrated, the remaining comparisons use only this source and this detector.

\subsection{The two comparisons}
For an intervention by a deterministic channel $C$ between two words define
\begin{align}
 K&=\langle f(GH)f(HG)\rangle, &
 L(C)&=\langle f(HCG)f(HG)\rangle, \label{eq:cross}\\
 J(C)&=\frac{L(C)+q^2}{q+q^2}. &&\label{eq:reset}
\end{align}
Here $K$ compares the two possible block orders. The reference $q^2$ is the mean of $f(G)^2 f(H)^2$ with independent records. $J$ compares an interrupted signal to the uninterrupted one and includes a reference contribution. It can be obtained by adding the same independent fair sign times $q$ to the two signals in $L(C)$ and dividing their mean product by the mean square of the marked uninterrupted signal. Indeed $L(I)=q$ by idempotence of the limiting second moment. We give a calibration using a physical bypass below.

Let $E_i$ discard copy $i$ and supply a fresh normalized blank, passing the other copy unchanged. The blanks are independent. The two requirements are
\begin{equation}\label{eq:ind}
 \boxed{\quad K\le q^2,\qquad
        J(E_1 E_2)\le J(E_1)J(E_2).\quad}
\end{equation}
The first bounds the correlation left by reversing the block order. The second forbids a positive excess in the joint retention score of disjoint resets. Independence of the devices alone gives commutation of the resets. Factorization of this particular score is additional physical content.

\begin{theorem}[One detector without a dimension threshold]\label{thm:origin}
Full quantum theory is equivalent to the existence of the above clocks and detectors satisfying \eqref{eq:balance} and \eqref{eq:ind} on a cofinal collection of squares. Both inequalities must be equalities. The experiment implies, for every input difference $v$ and every binary outcome $a$ on the square,
\begin{equation}\label{eq:derived}
       \langle aG^2v\rangle=q\,av,\qquad q=\frac1{r^2-1}.
\end{equation}
The two comparisons in \eqref{eq:ind} can alternatively be replaced by the single inequality
\begin{equation}\label{eq:merged}
             \frac{K}{q+q^2}\ \le\ J(E_1)J(E_2).
\end{equation}
\end{theorem}
\begin{proof}
\emph{Metric and calibration.}
Right stationarity of the second moment gives $2Q(v)=Q(Tv)+Q(\Sigma v)$, since shifting the length average by one changes only boundary terms. Exchange symmetry makes both letters isometries of $Q$. Use coordinates in which $Q$ is the Euclidean squared norm. The closure of the words is a compact group $H_0$. As in the proof of Lemma~\ref{lem:orth}, the first and second moments equal Haar moments. In particular
\[
             I=\langle G^{\mathsf T} b^{\mathsf T} bG\rangle .
\]
Taking the trace gives $\|b\|^2=m$. Minimization gives $x=b^{\mathsf T}/m$ and $q=1/m$. Put $e=b^{\mathsf T}/\sqrt m$. Then
\begin{equation}\label{eq:tight}
 f(g)=e^{\mathsf T}ge,\qquad
 \langle G ee^{\mathsf T} G^{\mathsf T}\rangle
 =\langle G^{\mathsf T} ee^{\mathsf T} G\rangle=I/m .
\end{equation}
Equality of the two averages uses invariance under inversion. No irreducibility has entered.

\emph{Block order.}
In a Haar integral $U=GH$ is independent of $G$, and $HG=G^{-1}UG$. Averaging the second factor at fixed $U$ gives $\Tr U/m$ by \eqref{eq:tight}. Averaging the first against this class function permits the same conjugation. Thus
\begin{equation}\label{eq:ordergap}
 K=\frac1{m^2}\int_{H_0}(\Tr U)^2\,dU
   =q^2 s,\qquad s=\dim_{\R}\operatorname{End}_{H_0}(W).
\end{equation}
Indeed $\int U\otimes U\,dU$ is the orthogonal projection onto the invariant tensors, identified with matrices commuting with the group. The trace of the projection is $s$. The identity belongs to that space. Therefore $K\le q^2$ forces $s=1$. A proper invariant subspace would have a nonscalar commuting orthogonal projection. In fact the second moment is now
\[
 \Pi=\frac{\operatorname{vec}(I)\operatorname{vec}(I)^{\mathsf T}}m .
\]
Contracting the middle indices gives $\langle G^2\rangle=I/m$ on $W$. All changes to Haar integrals above concern moments of degree at most two in each independent word.

\emph{Composition.}
For any actual intervention $C$, first average $H$ and then $G$ in \eqref{eq:cross}. By \eqref{eq:tight},
\begin{equation}\label{eq:trace}
 L(C)=\frac{\Tr(C|_W)}{m^2},\qquad
 J(C)=\frac{1+\Tr(C|_W)}{m+1}=\frac{\Tr(C|_{V_B})}{m+1}.
\end{equation}
In the quantum case this last expression is the entanglement fidelity for a maximally mixed input \cite[Eq.~(16)]{nielsen}. Here it also holds before identifying any matrix cones. The added unit accounts for normalization. This explains the reference term in \eqref{eq:reset}. Each reset is an idempotent of rank $r$, by discarding and appending a blank. The joint reset has rank one. Put $D_B=m+1$ and $h=D_B-r^2\ge0$ by independent preparations. We have proved the two exact excess formulas
\begin{align}
 J(E_1 E_2)-J(E_1)J(E_2)&=h/D_B^2,\label{eq:resetgap}\\
 \frac{K}{q+q^2}-J(E_1)J(E_2)&=\frac{(s-1)D_B+h}{D_B^2}.\label{eq:combinedgap}
\end{align}
They hold before imposing either comparison. Thus either version forces $s=1$ and $h=0$. In particular \eqref{eq:derived} follows, including the strict inequality of \cite[Theorem 1]{clock}, $q>1/r^2$.

\emph{One reset suffices.}
Since \eqref{eq:trace} gives $J(E_1)=J(E_2)=r/(m+1)$ already under \eqref{eq:balance}, the merged inequality \eqref{eq:merged} can use just $J(E_1)^2$ on the right. Keeping both resets in \eqref{eq:ind} makes the sign of the dimension excess directly observable.

\emph{Completion and converse.}
Section~\ref{sec:complete} applies because the letters are irreducible volume isometries and products span each tested square. Conversely the clock from \cite[Lemma 9]{clock} gives $\Pi_0$ in Hilbert--Schmidt coordinates. Hence $Q$ is a positive multiple of that squared norm for every nonconstant local detector and both excesses vanish. For a rank-one projector $P$ in Hilbert dimension $d$, take
\[
 b(Z)=\Tr[(P\otimes I)Z],\qquad
 x=\left(P-\frac{I-P}{d-1}\right)\otimes\frac I d .
\]
This is an actual difference of two product preparations with $bx=1$, proportional to the traceless representative of $b$.
\end{proof}

\paragraph{A physical bypass.}
After the order comparison the action on $W$ has no fixed vector. Hence the mean of $G$ on $W$ vanishes. With probability $t$ pass the input directly to the detector, otherwise run the two words with the intervention. The contrast conditional on the words, averaging the bypass choice, is $t+(1-t)f(HCG)$. The uninterrupted mean square $t^2+(1-t)^2q$ is minimized at $t=q/(1+q)$. At that setting the mean product of interrupted and uninterrupted contrasts divided by the uninterrupted mean square is exactly $J(C)$. Thus the normalization can be set by minimizing one measured signal. It is independent of both resets.

\paragraph{How much access is needed?}
One may replace strict positivity in \eqref{eq:balance} by separation by the rows $bg$ of finite words and a positive minimum in \eqref{eq:match}. Indeed a zero direction of $Q$ remains zero after each letter by stationarity. The positive minimum forces $b$ to vanish on every such direction, contradicting separation. In particular there is no condition on the orbit of any other outcome. Section~\ref{sec:kernel} gives an alternative with finitely many word settings.
\section{Finite order and reset comparisons}\label{sec:kernel}
The finite prediction theorem uses all input directions through a gain matrix. A second option uses a calibrated metric and scalar comparisons. In contrast with the bounded list of lengths in \cite[Corollary 13]{clock}, here a law on individual words is part of the test. There is no external dimension bound.

Choose a finite probability distribution $\nu$ on finite words. Use independent draws from it throughout this section, reusing a draw when its symbol recurs. Define $Q,x,q,f$ by \eqref{eq:balance}--\eqref{eq:match} using this law and require
\begin{equation}\label{eq:finitebalance}
     Q>0\text{ on nonzero differences},\qquad Q(Tv)=Q(\Sigma v)=Q(v).
\end{equation}
For channels $g,h$ on the square compare their signals between the same independent outer words $a,d$,
\begin{equation}\label{eq:kernel}
 c(g,h)=q^{-1}\mathbb E_{a,d} f(agd)f(ahd),\qquad
 K_\nu=\mathbb E_{g,h} c(g,h)^2,\qquad
 J_\nu(C)=\frac{c(I,C)+q}{1+q}.
\end{equation}
In $K_\nu$ the two inner averages use independent pairs of outer words and the same $g,h$. This test replaces the comparison of orders. Arbitrary finite word laws need not be invariant under a change of order.

\begin{theorem}[Finite word settings]\label{thm:finite}
Full quantum theory is equivalent to the existence on the cofinal squares of clocks, detectors and finite laws satisfying \eqref{eq:finitebalance} and
\begin{equation}\label{eq:finitetest}
  K_\nu\le q^2,\qquad J_\nu(E_1 E_2)\le J_\nu(E_1)J_\nu(E_2).
\end{equation}
The law $\nu$ can be uniform on a finite list with repetitions. The finite mean of $G^2$ and the original long-time mean both act as $qI$ on $W$. The same law gives strict prediction gain with suitable local references.
\end{theorem}
\begin{proof}
Use the coordinates of \eqref{eq:tight}. As before, the letters are orthogonal, $q=1/m$, $f(g)=e^{\mathsf T}ge$ and $\mathbb E g^{\mathsf T}ee^{\mathsf T}g=qI$. We cannot assume inversion invariance of $\nu$. Set
\[
 X_\nu=\mathbb E g ee^{\mathsf T} g^{\mathsf T},\qquad
 P_\nu=\mathbb E g\otimes g,\qquad
 \Pi=m^{-1}\operatorname{vec}(I)\operatorname{vec}(I)^{\mathsf T}.
\]
Averaging $a$ and then $d$ gives $c(g,h)=\Tr(X_\nu g^{\mathsf T}h)$. Hence
$K_\nu=\Tr[(X_\nu\otimes X_\nu)P_\nu^{\mathsf T}P_\nu]$.
Since $P_\nu\Pi=\Pi P_\nu=\Pi$ and $\Tr X_\nu=1$, we have the exact identity
\begin{equation}\label{eq:defect}
 K_\nu-q^2=
 \frac{\|X_\nu-qI\|_F^2}{m}
 +\big\|(P_\nu-\Pi)(X_\nu^{1/2}\otimes X_\nu^{1/2})\big\|_F^2 .
\end{equation}
Indeed the contribution of $\Pi$ is $\Tr(X_\nu^2)/m$. Thus equality forces $X_\nu=qI$ and then $P_\nu=\Pi$. Every invariant tensor is fixed by $P_\nu$, so the commutant is scalar. Contraction gives the finite replay formula. We have $c(I,C)=\Tr(C|_W)/m$ for any intervention, so \eqref{eq:resetgap} holds with $J_\nu$. The proof of Theorem~\ref{thm:origin} now applies. As in the proof of Proposition~\ref{prop:cost}, the volume-preserving letters in the recovered matrix theory are unitary conjugations and $Q$ is proportional to the Hilbert--Schmidt squared norm. Thus the local law of \eqref{eq:local} gives strict gain for this sampler.

After the first inequality of \eqref{eq:finitetest} has been imposed, the second can again be checked with just one reset. Indeed $J_\nu(E_1E_2)=q/(1+q)$ and $J_\nu(E_1)=J_\nu(E_2)=r/(m+1)>0$. Hence the second inequality is equivalent to $J_\nu(E_1)\ge\sqrt{q/(1+q)}$.

Conversely use the finite formula of Proposition~\ref{prop:cost} for the quantum clock, with the rational choice in Section~\ref{sec:finite} if equal weights are desired. This gives $\Pi$ and hence both tests.
\end{proof}

\paragraph{A finite calibration using the same source.}
One can replace \eqref{eq:finitebalance} and the minimization by the following test. The measured rows $bg$ for $g$ in the support of $\nu$ must separate the states. Choose a source with $bx=1$, set $q=Q(x)$ and require, with $Q(\cdot,\cdot)$ the polarized form,
\begin{equation}\label{eq:reciprocal}
           Q(kx,ky)=q\,by .
\end{equation}
Use a spanning list of input differences $y$ and words $k$ of length at most the support size $l$. In particular $Q$ is positive definite and $m\le l$. The identity word gives the minimizing calibration. The vectors $kx$ through length $l-1$ span an invariant space $U$ since their spans grow until stationary. For a letter $D$, compare \eqref{eq:reciprocal} at $k$ and $Dk$. Invertibility of $k$ gives
$Q(Du,Dv)=Q(u,v)$ for $u\in U$ and all $v$. Since $D$ maps $U$ onto itself, it preserves $U^\perp$ in this metric. But $b$ kills $U^\perp$ by the identity word. Separation gives $U^\perp=0$, proving \eqref{eq:finitebalance}. Conversely that condition and minimization imply \eqref{eq:reciprocal}. If a finite set of contrasts $kx$ is independently known to span $W$, those contrasts can themselves serve as the input list. All settings then use one source with prefixes and one final detector.

\subsection{An integer lower bound for the finite comparison}
Retain the exact metric calibration \eqref{eq:finitebalance}, dropping both comparisons. Let $\mathcal G$ be the compact group generated in closure by the two letters in that metric. Its real commutant has dimension $s$. Let $\Pi_{\mathcal G}$ denote the full Haar tensor projection, which may have rank greater than one.

\begin{proposition}[Commutant bound]\label{prop:comm}
Writing $X=X_\nu$ locally for the forward detector moment, one has
\begin{align}
 K_\nu-sq^2
  &=\big\|(P_\nu-\Pi_{\mathcal G})(X^{1/2}\otimes X^{1/2})\big\|_F^2 \nonumber\\
  &\quad+\int_{\mathcal G}\big(\Tr((X-qI)g)\big)^2\dd g \ \ge 0 .\label{eq:comm}
\end{align}
Equality $K_\nu=sq^2$ holds exactly when $P_\nu=\Pi_{\mathcal G}$. In particular $K_\nu<2q^2$ forces the commutant to be scalar. The strict bound is sharp for this inference, even on a complex two-qubit register.
\end{proposition}
\begin{proof}
Every word fixes the Haar projection on both sides. Splitting $P_\nu^{\mathsf T}P_\nu$ into $\Pi_{\mathcal G}$ and the squared residual in the trace formula above gives the first squared norm and the term $\int(\Tr Xg)^2\dd g$. The Haar conjugation average of $X$ equals that of $ee^{\mathsf T}$, which is also the conjugation average of $\E_\nu g^{\mathsf T}ee^{\mathsf T}g=qI$. Hence the function $g\mapsto\Tr((X-qI)g)$ is orthogonal to the class function $\Tr g$, by averaging over conjugation. The integral therefore splits into the second term of \eqref{eq:comm} and $q^2\int(\Tr g)^2\dd g=sq^2$. 
For equality the integral must vanish. Full support and continuity imply $\Tr(Xg)=q\Tr(g)$ throughout the group. Put $A=P_\nu-\Pi_{\mathcal G}$. The real linear span of the matrices $g\otimes g$ is closed under multiplication and transpose, so it contains $A^{\mathsf T}A$. On each generator $g\otimes g$, taking the trace against $X\otimes X$ agrees with taking the trace against $q^2I$, since the two values are $(\Tr(Xg))^2$ and $q^2(\Tr g)^2$. Thus the first squared norm is $q^2\|A\|_F^2$, forcing $A=0$ even without assuming $X$ invertible. Conversely $P_\nu=\Pi_{\mathcal G}$ gives $X=qI$ by the same conjugation average and both terms vanish. Section~\ref{sec:split} gives equality with $s=2$.
\end{proof}

\begin{corollary}[Tolerances with exact balance]\label{cor:margin}
Assume \eqref{eq:finitebalance} and define
\[
 \delta=K_\nu-q^2,\qquad
 B_1=\sup_{v\ne0}\sqrt{Q(E_1v)/Q(v)} .
\]
The two strict tests below on a cofinal family suffice for full quantum theory.
\begin{equation}\label{eq:margin}
 \delta<q^2,\qquad
 (1+q)J_\nu(E_1)- B_1\sqrt{m(\sqrt m-1)\delta}>\sqrt q,
 \qquad m=1/q .
\end{equation}
The sampler need not be assumed to reproduce the Haar moment.
\end{corollary}
\begin{proof}
Proposition~\ref{prop:comm} gives $s=1$. Equation~\eqref{eq:defect} gives $\|X_\nu-qI\|_F\le\sqrt{m\delta}$. On $W$, $E_1$ is idempotent of rank $r-1$, so its Frobenius norm is at most $B_1\sqrt{r-1}$. If products fail to span, integrality gives $r^2\le m$. Then
\[
 (1+q)J_\nu(E_1)
 =qr+\Tr((X_\nu-qI)E_1|_W)
 \le\sqrt q+B_1\sqrt{m(\sqrt m-1)\delta},
\]
a contradiction. Apply the completion argument of Section~\ref{sec:complete}.
\end{proof}

Only the scalar comparisons here admit slack. Exact metric balance is retained on all differences. In particular the conclusion concerns the available dynamics even when the particular finite replay contraction has some error.
\section{What weaker tests miss}\label{sec:examples}
\subsection{The extra direction of a real pair}
Use finite powers of a real two-level system with all real quantum instruments. In local Hilbert dimension $d=2^j$ for $j\ge1$, $r=d(d+1)/2$ and $m+1=d^2(d^2+1)/2$. Thus $m+1-r^2=[d(d-1)/2]^2>0$. The missing directions are spanned by products of two antisymmetric matrices \cite{hardy}. They are symmetric on the pair and orthogonal to products of local symmetric matrices.

\begin{proposition}[Why product inputs or an average gain do not suffice]\label{prop:miss}
On every tested square of this theory one can obtain strict improvement for \emph{all} nonzero differences in the product span. Even the directional average over the full difference space can be strictly positive. Neither relaxation of \eqref{eq:positive} implies local tomography.
\end{proposition}
\begin{proof}
Use the real clocks of \cite[Sec.~7.1]{clock} and the construction of local references in \eqref{eq:local} with a traceless real symmetric basis and $r-1$ replacing $d^2-1$. The clock has scalar commutant, so in Hilbert--Schmidt coordinates $M$ is a positive scalar matrix and $Z=I/m$. Independent references give a scalar second moment on the product span after removal of the blank direction, and zero on its orthogonal complement. Write $P$ for the orthogonal projector onto this traceless product span and $k=r^2-1<m$ for its rank. In coordinates with $M=I$ one has $N=P/k$. Thus \eqref{eq:gainform} gives relative improvement
\[
             \frac{2\|Pv\|^2}{mk\|v\|^2}-\frac1{m^2}.
\]
It is positive on the traceless product span and negative on its orthogonal complement. Its uniform spherical mean is $1/m^2$ since the mean squared projection of a unit vector is $k/m$. All unit directions can be scaled into physical differences by a common small factor about the maximally mixed state. For the real pair below the three values are $5/324$, $-1/81$ and $1/81$, respectively.
\end{proof}

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=9.4cm,y=.37cm,>=stealth,font=\small]
\fill[blue!4] (0,0)--(1,0)--(1,5)--(0,5)--cycle;
\fill[orange!8] (0,0) rectangle (1,-4);
\draw[->] (0,-4.5)--(0,6) node[above] {$324\,\Gamma$};
\draw[->] (0,0)--(1.07,0) node[right] {$t$};
\draw[gray,dashed] (0,4)--(.888889,4)--(.888889,0);
\draw[gray,dashed] (0,5)--(1,5)--(1,0);
\draw[gray,dashed] (.44444,0)--(.44444,-4.2);
\draw[very thick,blue!60!black] (0,-4)--(1,5);
\foreach \x/\y in {0/-4,.444444/0,.888889/4,1/5}
 \fill[blue!60!black] (\x,\y) circle[radius=2pt];
\foreach \y in {-4,0,4,5} \node[left] at (0,\y) {$\y$};
\node[below right] at (.023,-4.05) {hidden direction};
\node[anchor=east,fill=blue!4,inner sep=1.5pt] at (.856,4.48) {spherical mean};
\node[right,align=left] at (1.01,5) {product\\span};
\node[below] at (.44444,-4.2) {$4/9$};
\node[below] at (.888889,0) {$8/9$};
\node[below] at (1,0) {$1$};
\end{tikzpicture}
\caption{Two rebits. For $t=\|Pv\|^2/\|v\|^2$ the relative gain is $(9t-4)/324$. Averaging over the unit sphere gives $\E t=8/9$, in the positive region. A purely hidden difference has $t=0$.}\label{fig:rebit}
\end{figure}

\newpage
For example, let $Y_P$ denote the imaginary Pauli matrix. The two matrices
\[
 \rho_\pm=\tfrac14(I\otimes I\pm Y_P\otimes Y_P)
\]
are real, positive and of trace one, since $Y_P\otimes Y_P$ is a real symmetric involution of trace zero. They agree on all product effects. Their difference has precisely the negative endpoint in Figure~\ref{fig:rebit}. The dynamics can make this direction visible to the final detector. It is the reference overlap in \eqref{eq:gainform} that vanishes.

\subsection{Two explicit clocks}\label{sec:gates}
Let $H_2$ be the Hadamard matrix, $S_2=\operatorname{diag}(1,i)$, $C$ the controlled bit flip with first control, and $F$ the Hilbert swap. Use either sampled gate
\[
      U_{\C}=(H_2S_2\otimes I)C,\qquad U_{\R}=(H_2\otimes I)CF
\]
with interchange in the corresponding theory. The real gate has determinant one and lies on a continuous rotation path given by its real orthogonal plane decomposition. The complex gate has a Hermitian generator. Choose the first computational bit as detector and the difference of its eigenstates with a maximally mixed blank as source. Average uniformly over the distinct actions generated on traceless matrices. The accompanying verification program enumerates these actions as signed permutations of the Pauli basis, retaining even numbers of imaginary factors in the real case. It checks the full tensor projection and replay contraction by integer arithmetic. The largest minimal word lengths are $26$ and $17$ respectively.

\begin{center}
\small
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Pair & Actions & $q$ & $J(E_1)$ & $J(E_1 E_2)$ & Reset excess & Least gain\\
\midrule
Complex & $11\,520$ & $1/15$ & $1/4$ & $1/16$ & $0$ & $1/225$\\
Real & $1\,152$ & $1/9$ & $3/10$ & $1/10$ & $1/100$ & $-1/81$\\
\bottomrule
\end{tabular}
\end{center}
Here the gain is the relative improvement for local sources isotropic on their respective local matrix spaces. Both groups give $K=q^2$. For the real pair the additional direction is the tensor square of the imaginary Pauli matrix. Its product reference weight is zero. On that input the cross term in \eqref{eq:gainform} vanishes, leaving relative gain $-1/81$. This distinction survives despite complete mixing in the real traceless space.

\paragraph{An algebraic check of the complex action.}
For $V=U_{\C}$ the words $FV^6F$ and $(FV)^3FV^7FV$ act by conjugation as $X_P\otimes I$ and $Z_P\otimes I$ respectively. Here $X_P,Y_P,Z_P$ are the Pauli matrices. This follows by multiplying the displayed gates. Conjugating by swap supplies the other site. Commutation with all four Pauli conjugations forces a diagonal map in the Pauli basis. Suppress the subscript on Pauli letters in strings. Ignoring signs, the cycles of $V$ are
\[
 (IX),\quad (IY,XY,ZZ,IZ,XZ,ZY),\quad (XI,YX,ZI),
 \quad (XX,YI,ZX),\quad (YY,YZ).
\]
Swap joins the cycles into one orbit. Thus the commutant is scalar. This verifies the first gain value independently of the action count. The analogous parity orbits of the real gate are exhibited in Section~\ref{sec:split}.

\paragraph{A check away from equality.}
A much smaller law can give balance without the full tensor moment. Enumerate actions breadth first from the identity, appending the sampled gate before considering the swap at each node. For each Pauli axis take the first word whose transposed action takes the detector axis $ZI$ to that axis up to sign. A uniform choice among the $m$ representatives has isotropic backward detector moment. Its forward moment need not agree. The two terms of \eqref{eq:defect}, computed by integer contractions, give
\[
 \begin{array}{rcll}
 3682/50625 &=& 4/1125+3502/50625 &\quad\text{(complex)},\\
 736/6561   &=& 4/729+700/6561    &\quad\text{(real)}.
 \end{array}
\]
The displayed quantities are $\delta=K_\nu-q^2$. The uniform law on the entire group gives zero defect in both cases.

\subsection{The coefficient of the predictor}\label{sec:split}
Now use the \emph{real} gate $U_{\R}$ on a \emph{complex} two-qubit system. The traceless Hermitian space splits into the nine Pauli axes with even $Y_P$ count and the six with odd count. This is the symmetric and antisymmetric decomposition familiar from real Clifford averaging \cite[Theorems 3--4]{realrb}.

For the specified generators the decomposition can be checked directly. Writing $U=U_{\R}$, multiplication gives
\[
 (FU)^4=X_P\otimes I,\qquad U^4 F U^6 F U^2=-Z_P\otimes I.
\]
Swap gives the other site. Commuting with these conjugations forces diagonality in the Pauli basis, since the joint sign characters are distinct. Ignoring signs and writing $X,Y,Z$ for the Pauli letters in strings, the cycles of $U$ are
\begin{center}
\small
$\displaystyle
 (IX,ZX,YY,ZZ,IZ,XI),\quad (IY,YX,YZ),\quad (XX,ZI,XZ),\quad (XY,YI),\quad (ZY).
$
\end{center}
Together with the swap these cycles are transitive within each parity. Hence the two blocks are irreducible with scalar commutants and there is no intertwiner between them. With $m_i=9,6$, the replay is $I/m_i$ on each block. 
Choose the local outcome $I/2+(X_P+Y_P)/4$. The computational detector alone would miss the odd block. Both projections of this new detector have squared Hilbert--Schmidt length $1/4$ on the pair. Thus for the uniform group law
\[
 M=\tfrac14\big(I_9/9\oplus I_6/6\big)>0.
\]
It is invariant, and $P_\nu=\Pi_{\mathcal G}$ in detector coordinates. The finite comparison gives $K_\nu=2q^2=2/225$ by \eqref{eq:comm}, attaining the boundary of Proposition~\ref{prop:comm}.

For prediction use the isotropic local law \eqref{eq:local}. In Hilbert--Schmidt coordinates $S$ is scalar, so in detector coordinates $N$ has blocks $I/(2m_i)$. Multiplying the predictor by a fixed $c>0$ replaces $Z$ by $cZ$ in \eqref{eq:square}. The fractional gain on either block is
\begin{equation}\label{eq:rescale}
                \Gamma_c(v)=c(1-c)/m_i^2 .
\end{equation}
It is zero on the whole space at $c=1$. For every $0<c<1$ it is positive in all directions, despite reducibility. For $1\le c<2$ the original implication still holds since the trace argument gives $0<c\Tr Z<2$ and positive real parts, forcing $\Tr Z=1$. The isotropic quantum construction gives $c(2-c)/m^2>0$. For $c\ge2$ the trace bound is impossible. The example at small $c$ concerns the inference of irreducibility for the tested clock. The underlying theory in this example is quantum.
\subsection{A shorter exact sampler on two qubits}\label{sec:480}
For the complex sample $V$ and swap $F$ of Section~\ref{sec:gates}, $m=15$. The unrestricted quantum lower bound in \eqref{eq:design} is $226$. The actions here are signed permutations, so \eqref{eq:integral} raises it to $240$. We give an explicit list considerably shorter than the group enumeration. We use the principle of Pauli mixing followed or preceded by uniform Pauli conjugation \cite[Lemma 2]{cleve} and transitivity on unordered pairs in the sense of \cite{martin}.

\begin{proposition}[A list of 480 word actions]\label{prop:480}
A uniform law on $480$ distinct words in $V,F$ realizes $\Pi_0$. This is minimal among uniform sets of distinct actions containing all sixteen Pauli lifts of every selected unsigned permutation.
\end{proposition}
\begin{proof}
Label the fifteen axes by edges of a complete graph on $0,1,2,3,4,5$ according to
\[
\begin{array}{c|cccccccc}
 \text{axis}&IX&IY&IZ&XI&XX&XY&XZ&YI\\
 \text{edge}&01&02&12&34&25&15&05&35\\[2pt]\hline
 \text{axis}&YX&YY&YZ&ZI&ZX&ZY&ZZ&\\
 \text{edge}&24&14&04&45&23&13&03&
\end{array}
\]
Ignoring signs, the actions on edges are induced by $p=(0\,1)(2\,5\,3)$ and $s=(0\,3)(1\,4)(2\,5)$ respectively. They generate $S_6$. Indeed $p^3=(0\,1)$, and conjugation by $s$ gives $(3\,4)$. Conjugating this by powers of $p$ gives $(2\,4)$ and $(5\,4)$. Conjugating $(5\,4)$ by $s$ gives $(2\,1)$. These edges connect all six vertices. All sixteen Pauli conjugations are available by the identities for $V$ above. They are exactly the kernel on unsigned axes. A conjugation fixing each axis up to sign is determined by the signs on the four local $X_P,Z_P$ generators. Thus each vertex permutation has exactly sixteen actions above it. All are positive words because the generated action group is finite.

Identify vertex 5 with $\infty$ and the others with residues modulo five. Use the ten triples
\[
 \{\infty,i,i+1\},\qquad \{i,i+1,i+3\}\qquad(i\in\mathbb Z/5).
\]
Each pair lies in two triples. For pairs with $\infty$ this follows from the cycle, and each finite adjacent pair occurs once in each family. Each finite diagonal occurs twice in the second family. For each vertex $a$, join $b,c$ when $\{a,b,c\}$ is a listed triple. The other five vertices form a simple graph of degree two, hence a pentagon. Map $a$ to $\infty$ and its pentagon cyclically to the standard five-cycle, choosing one orientation and all five shifts. This gives thirty permutations.

For a fixed input edge, two choices of $a$ make it incident to $\infty$, two send it to a side, and two to a diagonal. Shifting cycles through all five possibilities of each kind, so each output edge occurs twice. Now include all sixteen Pauli lifts. On a pair of distinct input axes, the average over Pauli signs vanishes by orthogonality of the distinct sign characters. On two copies of one axis, the output axis is uniform. Hence the moment is $\Pi_0$.

Conversely, a uniform set consisting of complete lifts of $L$ permutations and realizing $\Pi_0$ must send each edge uniformly to the fifteen edges, so $15\mid L$. For a fixed output vertex, write $c_i$ for the number of these permutations sending vertex $i$ to it. Counting incidences for each input edge $ij$ gives $c_i+c_j=L/3$, so every $c_i=L/6$. Thus $30\mid L$, proving minimality in the stated class.
\end{proof}

Choosing the lexicographically first cyclic order at each vertex and shortest word representatives by breadth-first enumeration gives maximum length $24$ in the verification program. The full moment has $15^4=50\,625$ entries. The result gives $240\le\ell_*\le480$ for these two gates. The lower endpoint here is a bound for arbitrary weights. The optimality of $480$ concerns only the specified uniform complete lifts.

\section{Limits of the calibration}\label{sec:limits}

\paragraph{The sampling independence matters.}
On a classical pair with $T=I$ and first-bit readout, take the blank bit $0$ and $v=|01\rangle-|00\rangle$, using kets for deterministic classical preparations. The length-averaged word action is equally likely to be identity or swap. If the two local reference bits indicate whether $G$ and $H$, respectively, act as identity, they are independent fair bits but depend on the records. Then $bGv$ can be nonzero only if $G$ swaps. In that case $bHY=0$ for either $H$, so $\E A^2=0$. Independent reference bits with the same law give $\E A^2=1/4$. This explains the independence specified before \eqref{eq:ref}.

\paragraph{Finite observability is strictly weaker than visibility.}
On a classical pair of bits, let the continuous wait drain $01$ to $00$ at rate one with all other states fixed. Let $b$ read the first bit. The three rows $b,b\Sigma,b\Sigma T$ give on a zero-sum vector
\[
 v_{10}+v_{11},\qquad v_{01}+v_{11},\qquad
 e^{-1}v_{01}+v_{11}.
\]
These separate all differences. Every word fixes $00$ and $11$, however, and the outcome $01$ cannot distinguish them. Thus the single readout alone does not supply irreducibility. The comparison of signals imposes an additional constraint.

\paragraph{Why the input coverage matters.}
An unrestricted quantum experiment can be enlarged by an unobserved classical bit on each wire. Take direct sums of matrix cones indexed by the classical strings, with arbitrary quantum instruments conditional on the input string and with classical transitions. This is a finite causal theory with the usual product and interchange of both kinds of data. Run the original clocks on the quantum coordinates, ignore the bits in $b$ and supply fresh bits with blanks. All word statistics for the original sources, including interventions and replays, agree exactly at every length. Yet two states differing only in their bits always have zero signal. The local base has nontrivial perfectly separated direct summands and is not a full complex matrix base. A single apparatus cannot certify the absence of untested distinctions solely from the statistics of its chosen sources.

\paragraph{The role of a readable bit.}
If this premise is removed, keep arbitrary complex preparations and allow all normalized quantum instruments for which each nonzero branch has positive definite effect. These form a consistent restricted theory. Indeed if $E,F$ are nonzero composable branches and $F^*(I)\ge cI$ with $c>0$, then $E^*F^*(I)\ge cE^*(I)>0$. The property also survives products, randomization, grouping and routing. All channels and all sufficiently noisy binary effects remain, so states are separated and even the ideal advantage is achievable. No binary test can perfectly distinguish two states. Thus one nonconstant detector in the experiment cannot supply the exact readout required by the instrument conclusion.

\begin{proposition}[Finite gain without calibration]\label{prop:damp}
There is a theory satisfying the operational assumptions with continuous clocks and strict finite-law gain on every tested square, but lacking some unitary channels. The laws need not satisfy \eqref{eq:right}.
\end{proposition}
\begin{proof}
Use the countable circuit construction of \cite[Sec.~7.4]{clock} on finite qubit registers. Retain all preparations. Allow countable dense unitary gate groups on each register, closed under placements, inverses and permutations, and include the ideal sampled gates of \cite[Lemma 9]{clock}. Take a countable menu of destructive measurements including a perfect bit and a finite informationally complete test on each type. Close under finite circuits with classical control and randomization. All state spaces and products are quantum.

On each fixed register only countably many unitary channels are actual. To see this, condition on all external random choices in a finite circuit. Extremality of a unitary channel forces every positive-weight choice to produce that channel. Each remaining circuit description is a fixed processor with all its branch preparations supplied as one finite program. Programs for distinct exact unitary channels have orthogonal supports \cite{nc}. Indeed for pure programs $a,b$, a dilation sends $\psi\otimes a$ to $U_a\psi\otimes e_a$ by purity and linearity. Preservation of inner products gives $\langle a,b\rangle I=\langle e_a,e_b\rangle U_a^*U_b$. For mixed programs use extremality on every pure component in their supports. Thus each description gives finitely many distinct unitary channels, and there are countably many descriptions.

Choose on each square a finite ideal law from Proposition~\ref{prop:cost} and the isotropic references. Change the clock to the actual semigroup
\[
 T_t^{(\gamma)}=e^{-\gamma t}\Ad_{U_t}+(1-e^{-\gamma t})\mathcal D_0,
 \qquad \gamma>0 ,
\]
where $\Ad_U(\rho)=U\rho U^*$ and $\mathcal D_0$ replaces the input by the maximally mixed state. For $t>0$ this channel is in the relative interior of the convex hull of unitary conjugations, since $\mathcal D_0$ is their Haar average. The simplex argument in Proposition~\ref{prop:cost} represents it exactly by a finite mixture from the dense gate group. These are actual channels at each time, with the semigroup law since the replacement commutes with all conjugations.

Keep the same finite list of instruction strings. The gain matrix is continuous in $\gamma$ and positive definite at zero. Hence strict positivity persists for some $\gamma>0$, chosen separately on each square. Yet the unit wait strictly contracts volume, contradicting the isometry consequence of \eqref{eq:right} with strict gain. In the long-time experiment the expected squared attenuation at length $j$ is $[(1+e^{-2\gamma})/2]^j$, making the limiting detector form zero. This proves the separation.
\end{proof}

\section{Conclusion}
The strict prediction advantage has two distinct implications. A missing product direction makes the gain nonpositive on some input. A second invariant component would force the replay trace to be at least two. Once both are excluded, the continuous clock supplies the connected control required for the exact instrument theorem. A finite sampler can replace long-time averaging with an additional calibration. The damped clocks show why strict improvement on a finite list, even with full input coverage, cannot by itself certify that calibration.

\begin{center}
\small
\begin{tabular}{@{}p{.21\linewidth}p{.37\linewidth}p{.34\linewidth}@{}}
\toprule
Criterion & Calibration & Decisive comparison\\
\midrule
Theorem~\ref{th:main} & Independent local references & Strict gain in every direction\\
Theorem~\ref{th:right} & Finite law and \eqref{eq:right} & Same gain with finite draws\\
Theorem~\ref{thm:origin} & Exchange balance and minimum & Order and reset excesses\\
Theorem~\ref{thm:finite} & Finite law and metric balance & Kernel and reset comparisons\\
\bottomrule
\end{tabular}
\end{center}

\end{document}